\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\rank}{\operatorname{rank}}

\title[Single-Centre Enlargement Barriers for Masked Matrix Multiplication]{Single-Centre Enlargement Barriers, Lifted-Rate Witnesses, and Reversed-Product Obstructions for Masked Matrix Multiplication Data Structures}

\author{Justin Bronder}
\address{Corabo Inc., San Jose, CA, USA}
\email{bronder@corabo.com}

\date{January 3, 2027}

\begin{document}

\begin{abstract}
We analyze the block-tensor enlargement framework introduced by Alman, Nogler, and Vassilevska Williams (arXiv:2612.46974v1) for subquadratic-space, sub-$\sqrt{N}$-query matrix multiplication data structures. First, we construct an explicit $\mathbb{Q}$-rational right-shared base family $T_{(k_1,k_2)}^{\mathrm{shared}}$ achieving central length $d = (k_1 - 1)(k_2 - 1) + 1$ for every $k_1, k_2 \ge 2$, and prove via $\mathbb{Q}[[\varepsilon]]$ spanning-tree elimination that $d \le r + 1 - \lceil 2\sqrt{r - 1}\rceil$ for every strict two-weight bijective Definition~5.1 identity, showing that the five-product identity $T_5$ uniquely maximizes the uniform score. Second, we prove that the supremum of the uniform score over all binary single-centre enlargement trees from arbitrary bijective Definition~5.1 leaves—including asymmetric joins and unsaturated intermediate nodes—is attained in the limit of balanced squaring of $T_5$, lying in $[0.19002306335313010928853, 0.19002306335313010928864]$. Third, we establish obstructions against natural escape routes: a fixed-decoder $d \le 4$ Replacement Lemma for $T_5 \otimes T_5^{\mathrm{rev}}$, a three-coordinate degree-$3H$ coefficient-extraction witness refuting a reversed $25$-product candidate, a full rational rank audit of crossing slices in $T_5^{(4)}$, and $\mathbb{F}_{101}$ Koszul exclusions removing $599/692$ two-block and $27/48$ three-block candidates. Fourth, we certify explicit $21$-orbit lifted-rate witnesses at $8$ and $16$ positions improving both unrounded Table~1 targets, together with idealized thin-strip crossover scales.
\end{abstract}

\maketitle

\section{Introduction}

Alman, Nogler, and Vassilevska Williams~\cite{ANVW2026} (hereafter ANVW) recently broke the dual-exponent barrier for matrix multiplication data structures: given matrices $A, B \in \F^{N \times D}$ with $D = \lceil\sqrt{N}\rceil$, their data structure uses $O(N^{1.9997334})$ preprocessing time and space and answers any adaptive single-entry inner-product query $(A B^T)_{i,j}$ in $O(N^{0.4997334})$ worst-case time, with subquadratic space and $O(N^{1/2 - \Omega(1)})$ query time persisting up to $D = N^{0.5012157}$. Their engine combines a bijective five-product border identity $T_5$ (dating back to Coppersmith~\cite{Coppersmith1982}), an iterative central-block enlargement lemma (ANVW Lemma~6.1) applied to tensor powers of $T_5$, and a rate-optimization theorem (ANVW Theorem~5.8(ii)) converting block-tensor identities into data-structure exponents.

Because ANVW's explicit Table~1 optimization uses the four-position identity $T_5^{(4)}$ ($625$ products, central length $184$, uniform score $\sigma \approx 0.1900226$), a natural question is whether significantly larger uniform scores or substantially stronger exponents can be obtained inside the same one-sided block-tensor enlargement architecture—for example via alternative base identities, asymmetric or unsaturated enlargement trees, reversed-factor products such as $T_5 \otimes T_5^{\mathrm{rev}}$ or $T_{25} \otimes T_{25}^{\mathrm{rev}}$, secondary enlargement of crossing blocks, or higher-position rate lifts.

The present paper maps the exact boundary of this architecture. We prove that single-centre binary enlargement trees saturate sharply at $S \approx 0.1900230633531301$—only $5.85 \times 10^{-13}$ above ANVW's $8$-position score—while also providing explicit, machine-certified $8$- and $16$-position lifted-rate witnesses that strictly improve both unrounded Table~1 targets, together with exact algebraic obstructions explaining why the most tempting two-sided and multi-block extensions fail under inherited decoding.

\subsection{Main Results and Reader's Guide}

Table~\ref{tab:summary} summarizes our results and separates hand-proved theorems from computer-assisted finite certificates (verified in 74-digit outward \texttt{Decimal} interval arithmetic and exact rational/finite-field linear algebra in Section~\ref{sec:verification}).

\begin{table}[ht]
\centering
\caption{Summary of structural barriers, obstructions, and certified rate witnesses.}
\label{tab:summary}
\small
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.21\textwidth} >{\raggedright\arraybackslash}p{0.36\textwidth} >{\raggedright\arraybackslash}p{0.33\textwidth} @{}}
\toprule
Result & Statement & Method and Scope \\
\midrule
Theorem~\ref{thm:shared-family} (\S\ref{sec:twoweight}) &
Explicit $\Q$-family $T_{(k_1,k_2)}^{\mathrm{shared}}$ with $r = k_1 k_2 + 1$, $d = (k_1 - 1)(k_2 - 1) + 1$ &
Hand proof + exact $\Q$ expansion; $\{-1, 0, 1\}$ biorthogonal bases, zero deg-$3$ tail \\
\addlinespace[4pt]
Theorem~\ref{thm:twoweight-opt} (\S\ref{sec:twoweight}) &
$d \le r + 1 - \lceil 2\sqrt{r-1}\rceil$; unique strict $2$-weight bijective score max at $r = 5$ ($T_5$) &
Hand proof via $\Q[[\varepsilon]]$ spanning-tree elimination; no exact-centre assumption \\
\addlinespace[4pt]
Theorem~\ref{thm:tree-ceiling} (\S\ref{sec:tree}) &
Single-centre tree supremum $S \in [0.19002306335313010928853,\allowbreak\; 0.19002306335313010928864]$ &
Finite 74-digit interval base ($n \le 31$, $2{,}675$ states $< 20$, $3{,}416$ joins) + hand induction ($n \ge 32$) \\
\addlinespace[4pt]
Theorem~\ref{thm:replacement}, Prop.~\ref{prop:rev25}, Prop.~\ref{prop:slices}, Prop.~\ref{prop:koszul} (\S\ref{sec:obstructions}) &
$d \le 4$ on $T_5 \otimes T_5^{\mathrm{rev}}$ (fixed decoders); deg-$3H$ witness refuting $T_{25}^{\mathrm{rev}}$ $0.1900489$; slice ranks of $T_5^{(4)}$; $\F_{101}$ Koszul scan ($599/692$, $27/48$) &
Hand proofs + exact $\Q$ RREF and $\F_{101}$ Koszul flattenings ($p \in \{1, 2\}$) \\
\addlinespace[4pt]
Theorem~\ref{thm:lifted} (\S\ref{sec:lifted}) &
Certified $21$-orbit $8$- and $16$-pos witnesses: $\beta > 0.00026666375518028995$, $\delta_* > 0.5012157782273753317$ &
74-digit 2-ULP outward intervals via ANVW Thm.~5.8(ii), Prop.~4.5, Thm.~7.5 \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Scope boundary.} Theorem~\ref{thm:tree-ceiling} completely closes binary single-centre enlargement trees within ANVW's fixed disjoint-row orientation (Definition~5.1). It does \emph{not} rule out base identities with multiple simultaneously long outputs, simultaneous non-central enlargements, or two-sided laser-method embeddings that abandon block-wise disjoint row sets. Likewise, the uniform score $\sigma$ is a single-number proxy and does not by itself bound the lifted frontier $\delta_*$ across all weightings.

\section{Preliminaries and ANVW Table 1 Replay}\label{sec:prelim}

We adopt the notation of ANVW~\cite[\S\S 5--7]{ANVW2026} (verified against \texttt{arXiv:2612.46974v1}).

\subsection{Block-Tensor Identities, Uniform Score, and Enlargement}

In ANVW Definition~5.1, a \emph{block tensor} is a sum of matrix-multiplication blocks indexed by $\beta \in B$, each having nonempty row set $I_\beta$, middle index set $K_\beta$, and column set $J_\beta$, where the row sets $\{I_\beta\}_{\beta \in B}$ are \emph{pairwise disjoint} (fixing the disjoint-row orientation: left variables $x_{ik}$ belong to unique blocks, while right variables $y_{kj}$ may be shared across blocks sharing a middle index $k$ and column $j$). A \emph{bijective} border identity realizes $|O| = P_{\mathrm{base}} = r$ bilinear products matching the $r$ output coordinates $o \in O$ of inner-product lengths $d_o = |K_{\beta(o)}|$. Its \emph{uniform score} (ANVW Definition~5.6) is
\begin{equation}\label{eq:score}
  \sigma = \frac{2\sum_{o \in O}\log d_o}{|O|\bigl(2\log P_{\mathrm{base}} - \log|O|\bigr)}
  = \frac{2\sum_{o \in O}\log d_o}{r\log r} \qquad (\text{when } |O| = P_{\mathrm{base}} = r),
\end{equation}
using natural logarithms throughout.

Suppose an identity has $r$ products, $u$ left variables, $v$ right variables, and a single distinguished central output of length $d$ in the exact-centre sense of ANVW~(6.2), with outside variable counts $a = u - d$ and $b = v - d$. Over the rational function field $\Q(\varepsilon)$, full column rank of the encoding matrices $U, V$ (ANVW Footnote~7) implies $\rank(U) = a + d$ and $\rank(V) = b + d$. By~(6.2), the $a$ non-central left columns annihilate all $b + d$ right columns, forcing $b + d \le \dim\ker(U_0^T) = r - a$, i.e.,
\begin{equation}\label{eq:rank-cap}
  a + b + d \le r.
\end{equation}
When tensoring two single-centre identities $x = (r_x, u_x, v_x, d_x)$ and $y = (r_y, u_y, v_y, d_y)$ in their given disjoint-row orientations, the product has rank $R = r_x r_y$, tensor central length $h = d_x d_y$, and outside counts
\[
  a' = u_x u_y - h = a_x a_y + a_x d_y + d_x a_y, \qquad
  b' = v_x v_y - h = b_x b_y + b_x d_y + d_x b_y.
\]
ANVW Lemma~6.1 enlarges the joint central block to any integer length $D \in [h, R - a' - b']$ (attaining the full cap $R - a' - b' = h + a_x b_y + b_x a_y$ when both children satisfy equality in~\eqref{eq:rank-cap}), preserving all non-central lengths and outside counts, and updating the new variable counts to $(a' + D, b' + D)$. Writing $M = \sigma \log r$, each binary join satisfies the exact additive-plus-gain identity
\begin{equation}\label{eq:M-rec}
  M_z = M_x + M_y + \frac{2}{R}\log\frac{D}{h}.
\end{equation}

Starting from the five-product identity $T_5$ with $(r, u, v, d) = (5, 4, 3, 2)$ ($\sigma(T_5) = \frac{2\log 2}{5\log 5} \approx 0.1722706$), repeated full balanced squaring produces the canonical sequence $C_{2^k} = T_5^{(2^k)}$ summarized in Table~\ref{tab:canonical}.

\begin{table}[ht]
\centering
\caption{Canonical balanced squaring sequence $C_{2^k} = T_5^{(2^k)}$ from $T_5$ (truncated decimals).}
\label{tab:canonical}
\small
\begin{tabular}{@{} r r r r r @{}}
\toprule
Products $r$ & Left $u$ & Right $v$ & Central length $d$ & Uniform score $\sigma$ \\
\midrule
$5$ & $4$ & $3$ & $2$ & $0.1722706232293572202$ \\
$25$ & $20$ & $13$ & $8$ & $0.1894976855522929422$ \\
$625$ & $520$ & $289$ & $184$ & $0.1900226154876899026$ \\
$390{,}625$ & $340{,}960$ & $154{,}081$ & $104{,}416$ & $0.1900230633525452681$ \\
$152{,}587{,}890{,}625$ & $139{,}749{,}637{,}120$ & $47{,}236{,}870{,}081$ & $34{,}398{,}616{,}576$ & $0.1900230633531301092$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Rate Equations and Table 1 Replay}

For $n \in \{4, 8, 16\}$ positions of the canonical $T_5$-cube, types are subsets $\tau \subseteq [n]$ with block multiplicities $m_\tau = 4^{n - |\tau|}$ and inclusion counts $c_{\tau S} = 4^{|\tau| - |S|}$ for $S \subseteq \tau$ (zero otherwise). Given a rational output probability distribution $p = (p_\tau)$ with $\sum_\tau p_\tau = 1$, a compatible (monotone: $S \subseteq \tau \implies 0 \le w_S \le w_\tau$) weight vector $w = (w_S)$, and parameters $\theta \ge 0$, $0 \le \eta \le \mu = \sum_\tau p_\tau w_\tau$, ANVW Eqs.~(5.4) and~(7.2) define
\begin{gather*}
  H = \sum_\tau p_\tau \log\frac{m_\tau}{p_\tau}, \quad
  L = \sum_\tau p_\tau \log d_\tau, \quad
  A = \sum_S m_S e^{-\theta w_S}, \quad
  Z_\tau = \sum_{S \subseteq \tau} c_{\tau S} e^{w_S}, \\
  f = \log A + \theta\eta, \quad
  \xi = \sum_\tau p_\tau \log Z_\tau - \eta, \quad
  (\nu, E, \Gamma, Q) = \left(\frac{H}{2L},\ \frac{2n\log 5 - H}{2L},\ \frac{H - f}{L},\ \frac{\xi}{L}\right).
\end{gather*}
For a target dimension exponent $\delta \in [1/2, 1)$ and tile exponent $t \in (0, \delta]$ satisfying $\nu t < 1$, ANVW Theorem~5.8(ii), Proposition~4.5, and Eq.~(7.3) give encoding, table, and adaptive worst-case query exponents (before $+o(1)$)
\begin{equation}\label{eq:exponents}
  p_{\mathrm{enc}} = 1 + \delta + t(E - 1), \quad
  p_{\mathrm{tab}} = 2 - t\Gamma + g(\delta, t), \quad
  q_{\mathrm{query}} = \delta - t(1 - Q),
\end{equation}
where $g(\delta, t) = [2\delta - 1 + (\nu - 2)t]_+^2 / (4(\delta - t))$ (and $g = 0$ if $t = \delta$). At $\delta = 1/2$, equal savings $2 - p_{\mathrm{tab}} = \frac{1}{2} - q_{\mathrm{query}}$ occur at $t = 2z/((\nu - 2)^2 + 4z)$ with $z = \Gamma + Q - 1 > 0$. The frontier where $p_{\mathrm{tab}} = 2$ and $q_{\mathrm{query}} = 1/2$ intersects at $t_* = 2\Gamma/((\nu - 2Q)^2 + 4\Gamma Q)$ and $\delta_* = \frac{1}{2} + t_*(1 - Q)$ whenever $\frac{\partial}{\partial t}(g - t\Gamma)\big|_{t = t_*} > 0$, $p_{\mathrm{enc}} < 2$, $\nu t_* < 1$, and Theorem~7.5's monotonicity condition $2\delta + 1 - (\nu + 2)t_* > 0$ holds on $[1/2, \delta_*]$.

Replaying ANVW Table~1 ($n = 4$, six symmetry classes, central length $184$) in 74-digit outward interval arithmetic confirms:
\begin{itemize}
\item \emph{Set 1} ($\delta = 1/2$, $t = 0.003554686853$): $\mu = 1.365837709\dots$, $\nu = 9.333551600\dots$, $E = 9.650679343\dots$, $\Gamma = 0.171289115\dots$, $Q = 0.924982585\dots$, giving $p_{\mathrm{enc}} = 1.530750456\dots$, $p_{\mathrm{tab}} = 1.9997333365827\dots$, $q_{\mathrm{query}} = 0.49973333658278\dots$, and common saving $\beta = 0.0002666634172126\dots$
\item \emph{Set 2} (frontier): $\mu = 2.031045582\dots$, $\nu = 7.368275826\dots$, $E = 7.466462850\dots$, $\Gamma = 0.065686767\dots$, $Q = 0.659815271\dots$, giving $t_* = 0.0035738687295\dots$ and $\delta_* = 0.5012157755649705\dots$
\end{itemize}

\section{Right-Shared Base Family and Sharp Two-Weight Optimality}\label{sec:twoweight}

For variable-disjoint two-weight identities (e.g., Sch\"onhage's $3 \times 3$ identity with $r = 10, d = 4, \sigma \approx 0.120412$), an outer $\langle k_1, 1, k_2\rangle$ block and central $\langle 1, d, 1\rangle$ block satisfy $d \le (k_1 - 1)(k_2 - 1)$. ANVW's Definition~5.1 relaxes block disjointness to disjoint \emph{row} sets, allowing right variables to be shared across blocks. We first construct a closed-form $\Q$-rational family achieving the exact $+1$ gain from right-variable sharing for every $(k_1, k_2)$, and then prove an unconditional sharp bound showing that $r = 5$ ($T_5$) is uniquely score-optimal across all strict two-weight bijective Definition~5.1 identities.

\begin{theorem}[Closed-form right-shared family $T_{(k_1, k_2)}^{\mathrm{shared}}$]\label{thm:shared-family}
For every integers $k_1, k_2 \ge 2$, there exists an explicit $\varepsilon$-homogeneous bijective Definition~5.1 border identity $T_{(k_1, k_2)}^{\mathrm{shared}}$ over $\Q$ with encoding coefficients in $\{-1, 0, 1\}$, product count $r = k_1 k_2 + 1$, outer block $\langle k_1, 1, k_2\rangle$, central block $\langle 1, d, 1\rangle$ of length
\[
  d = (k_1 - 1)(k_2 - 1) + 1
\]
sharing one right variable $y_0$, variable counts $(n_A, n_B) = (k_1 + d,\, k_2 - 1 + d)$, and exact degree-$2$ central decoding with zero higher-degree error.
\end{theorem}

\begin{proof}
Set $t = (k_1 - 1)(k_2 - 1)$ and $d = t + 1$. Index the outer variables by $x_i$ ($0 \le i < k_1$) and $y_j$ ($0 \le j < k_2$), the central left variables by $p_0$ and $p_{a,b}$ ($1 \le a < k_1$, $1 \le b < k_2$), and the central right variables by the shared $y_0$ together with $q_{a,b}$ ($1 \le a < k_1$, $1 \le b < k_2$). Define $k_1 \times k_2$ matrices $\alpha^{(a,b)} = E_{a,b} - E_{0,b}$ (zero column sums) and $\beta^{(a,b)} = E_{a,b} - E_{a,0}$ (zero row sums, and crucially $\beta^{(a,b)}_{0,0} = 0$ for all $a,b$). Because $b' \ge 1$ implies $\alpha^{(a',b')}_{a,0} = 0$, these families are exactly biorthogonal:
\[
  \sum_{i=0}^{k_1-1}\sum_{j=0}^{k_2-1} \alpha^{(a',b')}_{i,j}\,\beta^{(a,b)}_{i,j} = \delta_{(a',b'),(a,b)}.
\]
Define $k_1 k_2$ outer products $P_{i,j}$ and one central product $P_{\mathrm{cen}}$ by
\begin{align*}
  P_{i,j} &= \left(x_i + \varepsilon\sum_{a,b} \alpha^{(a,b)}_{i,j}\, p_{a,b} + \varepsilon^2 \delta_{i,0}\delta_{j,0}\, p_0\right)\!\left(y_j + \varepsilon\sum_{a,b} \beta^{(a,b)}_{i,j}\, q_{a,b}\right), \\
  P_{\mathrm{cen}} &= -\!\left(\sum_{i=0}^{k_1-1} x_i\right)\!\left(\sum_{j=0}^{k_2-1} y_j\right).
\end{align*}
Each $P_{i,j}$ leads at degree $0$ with $x_i y_j$, decoding its own singleton outer output with weight $0$. In the sum $P_{\mathrm{cen}} + \sum_{i,j} P_{i,j}$: degree $0$ cancels identically; degree $1$ vanishes because $\sum_i \alpha^{(a,b)}_{i,j} = 0$ and $\sum_j \beta^{(a,b)}_{i,j} = 0$; degree $3$ vanishes identically because $p_0$ appears only at $(i,j) = (0,0)$ where every $\beta^{(a,b)}_{0,0} = 0$; and degree $2$ equals
\[
  \varepsilon^2\left(p_0 y_0 + \sum_{a=1}^{k_1-1}\sum_{b=1}^{k_2-1} p_{a,b} q_{a,b}\right),
\]
giving the central inner product of length $d = t + 1$ with weight $1$ (strict two-weight grading). Assigning the central block a fresh row, column $0$, common middle index $0$ for $y_0$, and fresh middle indices for each $(a,b)$ satisfies Definition~5.1.
\end{proof}

At $(k_1, k_2) = (2, 2)$, Theorem~\ref{thm:shared-family} recovers $T_5$ ($r = 5, d = 2, \sigma = 0.1722706232\dots$); at $(2, 3)$ it yields $r = 7, d = 3, \sigma = 0.1613071526\dots$ (vs.\ Sch\"onhage's $0.10177348\dots$); at $(3, 3)$ it yields $r = 10, d = 5, \sigma = 0.1397940009\dots$ (vs.\ $0.12041200\dots$); and at $(2, 4)$ it yields $r = 9, d = 4, \sigma = 0.1402066119\dots$

\begin{theorem}[Sharp two-weight bijective optimality of $T_5$]\label{thm:twoweight-opt}
Let $T$ be any strict two-weight bijective Definition~5.1 identity of product count $r \ge 2$ over characteristic zero having one output of length $d > 1$ and all remaining $r - 1$ outputs of length $1$ (with no exact-centre or $\varepsilon$-homogeneity assumption). Then
\begin{equation}\label{eq:twoweight-cap}
  d \le r + 1 - \lceil 2\sqrt{r - 1}\rceil.
\end{equation}
Moreover, the uniform score $\sigma = 2\log d / (r\log r)$ is uniquely maximized across all $r \ge 2$ at $r = 5, d = 2$, where equality forces the $K_{2,2}$ plus one shared right-variable geometry of $T_5$ (up to relabeling and block splitting).
\end{theorem}

\begin{proof}
By strictness of the two weights and ANVW's private-product condition, the long output must have the higher weight; its decoder uses its own private product together with $m \ge 1$ low-weight products, each of which decodes its own length-$1$ output as a singleton. Form the simple bipartite graph $G$ whose $m$ edges are the leading monomials $x_e y_e$ of these $m$ low-weight products on left and right variables. By Definition~5.1 (disjoint row sets), every connected component $C_i$ of $G$ has a single common middle index $k_i$, contains no left variable of the long output, and shares at most one right variable with the long output (namely at column $j_0$ if $k_i$ belongs to the long block's middle set).

Choose a spanning tree $T_i$ with $t_i$ edges in each component $C_i$, rooted at the unique shared right variable if present and at an arbitrary vertex otherwise. For each tree edge $e \in T_i$, divide the corresponding low-weight product by its initial power of $\varepsilon$ and nonzero scalar; since it leads with $x_e y_e$, the factor on the child side of $e$ equals that child variable modulo $\varepsilon$. Across all tree edges, the child variables on each side are distinct and their linear factor matrix is the identity modulo $\varepsilon$. By Hensel / power-series inversion over $\Q[[\varepsilon]]$, solve simultaneously for all $t = \sum_i t_i$ child-side linear factors to vanish identically. Because no left or right variable of the long output was chosen as a child variable, the long target inner product is unchanged and no error drops in $\varepsilon$-degree, while $t$ of the $m$ low-weight products vanish identically. Thus at most $m + 1 - t$ products remain in the long decoder, bounding the rank $d$ of its leading matrix by $d \le m + 1 - t$.

Each component $C_i$ has $t_i + 1$ vertices, so its bipartite edge count is at most $\lfloor (t_i + 1)^2/4\rfloor$. Merging positive component sizes increases the sum, giving
\[
  m \le \sum_i \left\lfloor\frac{(t_i + 1)^2}{4}\right\rfloor \le \left\lfloor\frac{(t + 1)^2}{4}\right\rfloor,
\]
whence $t + 1 \ge \lceil 2\sqrt{m}\rceil$ and $d \le m + 2 - \lceil 2\sqrt{m}\rceil$. Since $m \le r - 1$ and $m \mapsto m + 2 - \lceil 2\sqrt{m}\rceil$ is nondecreasing for $m \ge 1$,~\eqref{eq:twoweight-cap} follows.

Evaluating~\eqref{eq:twoweight-cap} for $r = 2, \dots, 11$ gives caps $d \le 1, 1, 1, 2, 2, 3, 3, 4, 5, 5$; direct comparison shows $\sigma(r, d_{\max}) < \sigma(5, 2) \approx 0.1722706$ for every $r \in \{2,\dots,11\} \setminus \{5\}$, while for $r \ge 12$ we have $\sigma \le 2/r \le 1/6 < \sigma(5, 2)$. At $r = 5, d = 2$, equality requires $m = 4$ and $t = 3$, forcing a single $K_{2,2}$ component; if no vertex were shared with the long output, orienting the $4$-cycle cyclically would eliminate all $4$ products and force $d \le 1$, contradiction. Thus one right variable is shared, recovering the geometry of $T_5$.
\end{proof}

\section{Exact Single-Centre Enlargement Tree Supremum}\label{sec:tree}

We now determine the exact supremum of the uniform score over all binary enlargement trees with single-centre enlargement.

\begin{theorem}[Single-centre enlargement tree ceiling]\label{thm:tree-ceiling}
Consider the family of all binary trees built from arbitrary bijective Definition~5.1 starting leaves of product count $r \ge 2$ that have a singleton exact central block in the sense of ANVW~(6.2) and all other outputs of length $1$. At each internal node, tensor the two children in their fixed Definition~5.1 disjoint-row orientations (excluding single-factor reversal) and enlarge only their joint central block to any integer length $D \in [d_x d_y,\, R - a' - b']$, preserving all other lengths and outside counts. The supremum of the uniform score~\eqref{eq:score} over this entire family is the canonical limit $S = \lim_{k\to\infty}\sigma(C_{2^k})$ of balanced full squaring from $T_5$, approached strictly from below and certified to satisfy
\[
  0.19002306335313010928853265862 < S < 0.19002306335313010928864003281.
\]
\end{theorem}

The proof splits cleanly into pure trees (leaves with numerical state $(5, 4, 3, 2)$) and mixed trees containing arbitrary starting leaves.

\subsection{Pure Trees: Finite Base (\texorpdfstring{$n \le 31$}{n <= 31}) and Induction (\texorpdfstring{$n \ge 32$}{n >= 32})}

In the canonical sequence $C_n$ ($n = 2^k$, rank $r = 5^n$), write $a = u - d$, $b = v - d$, and $z = ab/d^2$. Full squaring maps $(a, b, d)$ to $(a(a+2d),\, b(b+2d),\, d^2(1+2z))$ with
\begin{equation}\label{eq:z-inv}
  z' = \frac{z\bigl(z + 2(a+b)/d + 4\bigr)}{(1 + 2z)^2}
  \ge \frac{z(z+4)}{(1+2z)^2}
  = \frac{1}{4} + \frac{3z - 1/4}{(1+2z)^2} > \frac{1}{4} \qquad \forall z \ge \frac{1}{4}.
\end{equation}
At $C_{16}$ ($r = 5^{16}$, $d = 34{,}398{,}616{,}576$), $4ab > d^2$ holds directly ($z \approx 1.143$). Going from $C_n$ to $C_{2n}$ adds
\[
  \sigma(C_{2n}) - \sigma(C_n) = \frac{\log(1 + 2z)}{r^2\log r} < \frac{2}{r^2} = \frac{2}{5^{2n}},
\]
so $S = \lim_{k\to\infty}\sigma(C_{2^k})$ exists and obeys the exact tail bound
\[
  0 < S - \sigma(C_{16}) < \sum_{m \ge 5} \frac{2}{5^{2^m}} < \sum_{j \ge 32} \frac{2}{5^j} = \frac{5}{2 \cdot 5^{32}} = 1.073741824 \times 10^{-22}.
\]

For any pure tree of $n$ leaves (rank $r = 5^n$), define its weighted deficit $F = (S - \sigma)\log r$. By~\eqref{eq:M-rec}, joining children $x, y$ gives $F_z = F_x + F_y - \frac{2}{R}\log(D/(d_x d_y))$. We prove by strong induction on $n \ge 16$ the dichotomy:
\begin{enumerate}
\item[(Case 1)] Both children are full canonical trees of equal size $C_{n/2}$ (with any allowed root length $D$), in which case $F \ge 1/(3r^2)$.
\item[(Case 2)] In every other case, $F \ge r^{-5/4}$.
\end{enumerate}

For Case~1, $F(C_n) > (\sigma(C_{2n}) - \sigma(C_n))\log r = \log(1 + 2z)/r^2 \ge \log(3/2)/r^2 > 1/(3r^2)$ by~\eqref{eq:z-inv}, and shortening the root only increases $F$.

\paragraph{Finite base ($n \le 31$).} Using $\sigma(C_{16}) < S$ as a certified lower bound on $S$, the verification suite checks every pure tree through $n = 31$ in 74-digit outward interval arithmetic without illegal intermediate-monotonicity assumptions:
\begin{itemize}
\item $n \le 4$: all $5$ two-leaf states and all $165$ three-leaf states (including every intermediate root length) give $\max\sigma_3 < 0.18662175 < 0.187$; all $180$ four-leaf child pairs at full root cap show that every pair other than $(T_{25}, T_{25})$ scores strictly below $\mathrm{capped}(T_{25}, T_{25}, 159)$.
\item Generic split bound: for any $i + (n - i) = n$,~\eqref{eq:M-rec} gives $\sigma_z \le (i\,\mathrm{best}[i] + (n-i)\,\mathrm{best}[n-i])/n + 2/5^n$.
\item Balanced splits at $n = 8$ (cutoff $160$) and $n = 16$ (cutoff $100{,}000$): any child $X$ not equal to $C_{n/2}$ either has $\sigma(X)$ at most the $\text{cutoff}-1$ canonical score (giving the \emph{loose} bound) or has $d_X \ge \text{cutoff}$ and loses at least one integer unit (giving the \emph{tight} bound with local increment at most $2\log(5^n/\text{cutoff}^2)/(5^n\log 5^n)$). Both \emph{loose} and \emph{tight}, plus all unbalanced splits, satisfy $\sigma < \mathrm{capped}(T_{625}, T_{625}, 99{,}999)$ at $n = 8$ and $F > r^{-5/4}$ at $n = 16$ (with $\lfloor r^{1/4}\rfloor$ in the denominator conservatively over-approximating $r^{-5/4}$). For $17 \le n \le 31$, Case~1 is vacuous and $F > r^{-5/4}$ holds throughout; for all $n < 16$, $F > 10^{-12}$.
\end{itemize}

\paragraph{Analytic induction ($n \ge 32$).} Let $z$ join $x$ and $y$ with $n_x + n_y = n \ge 32$:
\begin{enumerate}
\item \emph{Some child has $< 16$ leaves:} Then $z$ is not Case~1, and $F_z > 10^{-12} - (2\log R)/R \ge R^{-5/4}$ since $(2\log R + 1)/R$ decreases for $R > e^{1/2}$ and equals $\approx 4.47 \times 10^{-21} < 10^{-12}$ at $R = 5^{32}$.
\item \emph{Both children have $\ge 16$ leaves ($5^{16} \le r \le s$), $s \ge r^{5/4}$:} Then $R = rs \ge r^{9/4}$ and $n_x < n_y$ (not Case~1). We have $(2\log R)/R + R^{-5/4} < (\frac{9}{2}\log r + 1)/r^{9/4} < 1/(3r^2) \le F_x$, verified at $r = 5^{16}$ and improving monotonically thereafter.
\item \emph{Both children have $\ge 16$ leaves, $r \le s < r^{5/4}$:} If either child is Case~2, its deficit is at least $s^{-5/4} > r^{-25/16} > r^{-7/4}$, exceeding $(4\log r + 1)/r^2$ at $r = 5^{16}$ and beyond. Otherwise both children are Case~1, so their leaf counts are powers of $2$, forcing $s = r$ ($n_x = n_y = k$). If both have full canonical length $d = d(C_k)$, then $z$ is Case~1. Otherwise write their lengths as $d - u_1, d - u_2$ with $u_1 + u_2 \ge 1$ and put $J = \sum_{i=1}^2 \log(d/(d - u_i)) \ge (u_1 + u_2)/d \ge 1/d$. Exact expansion gives $a'_{xy} = a^2 + 2ad - a(u_1 + u_2)$ and $b'_{xy} = b^2 + 2bd - b(u_1 + u_2)$, so the parent cap increases by
\[
  D_{\mathrm{cap}}(x, y) = D_0 + (a + b)(u_1 + u_2) \le D_0 + r d J,
\]
where $D_0 = d^2 + 2ab \ge d^2$ is the canonical cap. Relative to $C_{2k}$ (which has $F(C_{2k}) > 0$), shortening the children adds $2J/r$ to the deficit while increasing the parent gain by at most
\[
  \frac{2}{r^2}\left(\log\frac{D_z}{D_0} + J\right) \le \frac{2(1 + r/d)J}{r^2}.
\]
Because $1/r + 1/d < 1/2$ and $d \le r$, the net deficit obeys
\[
  F_z > \frac{2rJ}{r^2}\left(1 - \frac{1}{r} - \frac{1}{d}\right) > \frac{r/d}{r^2} \ge \frac{1}{r^2} = R^{-1} > R^{-5/4},
\]
closing the pure-tree induction.
\end{enumerate}

\subsection{Arbitrary Bijective Starting Leaves}\label{sec:other-leaves}

\begin{lemma}[Leaf count constraints]\label{lem:leaf-counts}
For any bijective Definition~5.1 leaf of product count $r \ge 2$ with singleton central block ($|I_{\beta_0}| = |J_{\beta_0}| = 1$, length $d \ge 1$) and all other blocks of length $1$, the outside counts $a = u - d$, $b = v - d$ satisfy $a \ge 1$, $a + b + d \le r$, and
\begin{equation}\label{eq:leaf-ab}
  r - 1 \le a(b + 1).
\end{equation}
\end{lemma}

\begin{proof}
Inequality~\eqref{eq:rank-cap} gives $a + b + d \le r$. By Definition~5.1, row sets $I_\beta$ are pairwise disjoint and nonempty across all blocks, so $a = \sum_{\beta \ne \beta_0} |I_\beta| \ge 1$ (since $r \ge 2$). The central output uses $d$ right variables $Y_0 = K_{\beta_0} \times \{j_0\}$, leaving $b = |Y \setminus Y_0|$ outside right variables. For each short block $\beta \ne \beta_0$ with $|K_\beta| = \{k_\beta\}$, the map $j \mapsto (k_\beta, j)$ is injective on $J_\beta$, and at most one column ($j = j_0$) can land in $Y_0$; hence $|J_\beta| - 1 \le b$, i.e., $|J_\beta| \le b + 1$. Summing gives $r - 1 = \sum_{\beta \ne \beta_0} |I_\beta|\,|J_\beta| \le a(b + 1)$.
\end{proof}

In particular, at $r = 5, d = 2$,~\eqref{eq:rank-cap} and~\eqref{eq:leaf-ab} uniquely force $(a, b, d) = (2, 1, 2)$, the pure state. Define the reserve function and payment function
\[
  B(r) = \frac{\frac{1}{2}\log r + \frac{5}{8}\log 5}{r}, \qquad
  P(R) = \frac{2\log R}{R} + B(R) = \frac{\frac{5}{2}\log R + \frac{5}{8}\log 5}{R}.
\]
Identically $P(5r) = B(r)$, and $P'(R) < 0$ for all $R \ge 2$. Therefore any child holding reserve $F \ge B(r)$ can join any partner of rank at least $5$ with nonnegative deficit and leave the parent holding reserve $F_z \ge B(R)$.

Every leaf of rank $r \ge 20$ satisfies $\sigma \le 2/r$ and holds reserve directly (verified at $r = 20$ and increasing in $r$). For $r < 20$, the verifier enumerates every integer tuple $(r, a, b, d)$ satisfying Lemma~\ref{lem:leaf-counts} and every binary factorization and intermediate root length, retaining the maximum $\sigma$-upper endpoint per $(u, v, d)$ state ($2{,}675$ states total, all with $F > 0$). Apart from the pure leaf $T_5$, exactly $6$ \emph{tiny} states ($r \in \{2, 3, 4\}, d = 1, \sigma = 0$) and $58$ \emph{small} states ($5 \le r \le 19$) lack reserve. Checking tiny-plus-reserve joins through $r < 100$ (with $S\log 2 > P(100)$ covering $r \ge 100$), enumerating joins of $(\text{small} \cup \text{tiny})$ with $T_5$ across all root lengths ($14$ additional unreserved \emph{extra} states: $3$ at $r = 30$, $11$ at $r = 35$, all with $F > 0$), verifying $F(x) > P(125 r_x)$ for every exception (covering all pure partners with $\ge 3$ leaves), and checking all $3{,}416$ remaining pairs (exception--exception, exception--two-leaf, and extra--$T_5$) at full cap confirms reserve slack at least $0.02555744 > 0$. This exhausts all mixed joins and proves Theorem~\ref{thm:tree-ceiling}.

\section{Reversed-Product Obstructions, Slice Ranks, and Koszul Exclusions}\label{sec:obstructions}

Why can one not escape Theorem~\ref{thm:tree-ceiling} by reversing one factor (trading $2ab$ for $a^2 + b^2$), enlarging a secondary crossing slice of $T_5^{(4)}$, or switching to a multi-block identity of small rank? We record four exact barriers.

\subsection{Fixed-Decoder Replacement Lemma for \texorpdfstring{$T_5 \otimes T_5^{\mathrm{rev}}$}{T\_5 x T\_5\^{}rev}}

Because $T_5$ has $(a, b, d) = (2, 1, 2)$, formally reversing one factor in $T_5 \otimes T_5^{\mathrm{rev}}$ gives input dimensions $4 \cdot 3 = 12$ on both sides, outside counts $12 - 4 = 8$ on each side, and formal rank cap $25 - 8 - 8 = 9$ (versus $d = 8$ in $T_{25}$, which would suggest $\sigma \approx 0.192425$). However, two obstructions intervene: first, $T_5^{\mathrm{rev}}$ shares a \emph{left} variable across blocks, exiting ANVW Definition~5.1 and breaking the disjoint-row sequence lookup of ANVW Lemma~A.4; second, even purely algebraically, keeping the inherited decoders forces $d \le 4$:

\begin{theorem}[Fixed-decoder replacement lemma for $T_5 \otimes T_5^{\mathrm{rev}}$]\label{thm:replacement}
In $T_5 \otimes T_5^{\mathrm{rev}}$ (formed from ANVW Eq.~(6.8)), fix all non-central and shared columns with their $\varepsilon$-exponents, the eight inherited mixed slice decoders (shifted by $\varepsilon^2$), and the exact all-products central sum. Then for any polynomial replacement columns on the unshared central slots, the attainable central length satisfies $d \le 4$ (attained by the un-enlarged tensor product).
\end{theorem}

\begin{proof}
Write $X = \langle x_0, x_1\rangle$ and $Y = \langle y_0, y_1\rangle$ for the stripped five-vectors of $T_5$ from ANVW~(6.8) (Theorem~\ref{thm:shared-family} at $k_1 = k_2 = 2$), where $X \perp Y$, $X^\perp = Y + \langle q\rangle$, $Y^\perp = X + \langle p_2\rangle$, and $p_2 \cdot q = 1$. In $T_5 \otimes T_5^{\mathrm{rev}}$, the fixed doubly-shared central pair has exponents $2 + 2 = 4$, locking the exact central all-products sum at degree $4$; meanwhile the mixed slice decoders are shifted by $\varepsilon^2$, requiring raw central cancellation in all unwanted degrees through $2$.

Reshape the degree-$j$ coefficient $A_j$ of any new left column (and $B_j$ of any new right column) into a $5 \times 5$ matrix. For $j \le 2$, orthogonality against the fixed degree-$0$ columns $Y \otimes X$ forces the first four rows of $A_j$ to annihilate $X$ and the first four columns to annihilate $Y$ (via the mixed sums), while global orthogonality supplies the fifth row and column because both $X$ and $Y$ have nonzero fifth coordinates. Thus
\[
  A_j \in W_L = Y^\perp \otimes X^\perp, \qquad
  B_j \in W_R = X^\perp \otimes Y^\perp \qquad (j \le 2).
\]
For $j \in \{0, 1\}$, testing additionally against degree-$1$ columns $Y \otimes p_2$ and $q \otimes X$ (together with global vanishing below degree $4$) forces $A_j \in X \otimes Y$ and $B_j \in Y \otimes X$, which consist entirely of fixed non-central directions orthogonal to the opposite encoding. Consequently only the degree-$2$ pairing $A_2 \cdot B_2$ can contribute to the degree-$4$ central inner product. Because $X \perp Y$, the pairing between $W_L = (X + \langle p_2\rangle) \otimes (Y + \langle q\rangle)$ and $W_R = (Y + \langle q\rangle) \otimes (X + \langle p_2\rangle)$ has rank exactly $1$, spanned by $(p_2 \otimes q) \cdot (q \otimes p_2) = 1$ (confirmed by exact rational RREF over $\Q$: $\dim W_L = \dim W_R = 9$, pairing rank $1$). Since the two shared variables on each side form one shared-shared match, at least $d - 3$ matched pairs must be new on both sides, forcing $d - 3 \le 1$, i.e., $d \le 4$.
\end{proof}

\subsection{Three-Coordinate Degree-\texorpdfstring{$3H$}{3H} Obstruction for Reversed \texorpdfstring{$T_{25}$}{T\_25}}

Reversing one $25$-product factor in $T_{25} \otimes T_{25}^{\mathrm{rev}}$ ($625$ products) yields input dimensions $20 \cdot 13 = 260$ on both sides, $196$ non-central variables per side, and formal cap $625 - 392 = 233 = 64 + 169$. Among the $64$ old central pairs, $5 \times 5 = 25$ are private on both sides; tagging $25 + 169 = 194$ would formally suggest $\sigma = \frac{2(544\log 2 + \log 194)}{2500\log 5} \approx 0.1900489215$. The next proposition rules out that tag-isolation certificate.

\begin{proposition}[Three-coordinate degree-$3H$ interference witness]\label{prop:rev25}
In $T_{25} \otimes T_{25}^{\mathrm{rev}}$ with $T_{25}$ realized over $\Q[\varepsilon]$ at degree $h_{25} = 10$ ($h = 2h_{25} = 20$), suppose new central pairs from the $169$-dimensional orthogonal complement are assigned total degree $H > h$ with tag $(1, 1)$ while non-central decoders are shifted by $H - h$ and old doubly-shared central terms remain untagged at degree $h$. Then an off-target monomial on the three-coordinate slice $((w, c), (c, w), (c, c))$ survives with nonzero coefficient $1$, identical tags $(1, 1)$, and total $\varepsilon$-degree $3H$.
\end{proposition}

\begin{proof}
Extend the encodings of $T_{25}$ ($a = 12$, $d = 8$, $b = 5$) to biorthogonal bases of $\Q^{25}$,
\[
  \bigl[\bar{U}_0(12),\, \bar{U}_1(8),\, \bar{U}_2(5)\bigr]
  \qquad\text{and}\qquad
  \bigl[\bar{V}_2(12),\, \bar{V}_1(8),\, \bar{V}_0(5)\bigr],
\]
so the orthogonal complement is $(\bar{U}_0 \otimes \bar{V}_2) \oplus (\bar{U}_2 \otimes \bar{V}_0)$ of dimension $12^2 + 5^2 = 169$. Pick a non-central left column $p \in \bar{U}_0$, its dual $p^* \in \bar{V}_2$ ($p^T p^* = 1$), and a shared right column $v \in \bar{V}_1$ such that $p v$ leads a short output $w$ at degree $h_{25}$. Let $\xi_L = p \otimes p^*$ and $\eta_R = p^* \otimes p$ be the new central pair with $g(\xi_L) + g(\eta_R) = H$. At $(w, c)$, $\xi_L \cdot (v \otimes p)$ decodes with coefficient $1$, tag $(1, 0)$, and degree $(H - h) + g(\xi_L) + h_{25}$; at $(c, w)$, $(p \otimes v) \cdot \eta_R$ decodes with coefficient $1$, tag $(0, 1)$, and degree $(H - h) + g(\eta_R) + h_{25}$; and at $(c, c)$, the untagged doubly-shared old central pair decodes with coefficient $1$, tag $(0, 0)$, and degree $h$. Their product has exact coefficient $1$, tags $(1, 1)$, and total $\varepsilon$-degree $2(H - h) + H + 2h_{25} + h = 3H$.
\end{proof}

\subsection{Crossing-Slice Rank Audit of \texorpdfstring{$T_5^{(4)}$}{T\_5\^{}(4)} and \texorpdfstring{$\F_{101}$}{F\_101} Koszul Exclusions}

In $T_5^{(4)}$ ($625$ products), the two paired $|\tau| = 2$ types $\{1,2\}, \{3,4\}$ have length $8$ while the four crossing $|\tau| = 2$ types $\{1,3\}, \{1,4\}, \{2,3\}, \{2,4\}$ remain at length $4$. Rebuilding both Lemma~6.1 enlargements over exact $\Q$ ($520$ left columns), fixing both outside coordinates independently to $\{P_{11}, P_{21}, P_{12}, P_{22}\}$, deleting the four target left columns (or all $16$ left columns of the crossing block), and row-reducing on the $25$-product slice yields the exact rank table below.

\begin{proposition}[Crossing-slice kernel audit of $T_5^{(4)}$]\label{prop:slices}
Across all $64$ choices of fixed short products on a crossing $|\tau| = 2$ slice of $T_5^{(4)}$, the exact rational kernel dimension of the kept left columns (including the $184$ enlarged central columns) is:
\begin{center}
\small
\begin{tabular}{@{} l r r r r @{}}
\toprule
Fixed short products & Cases & Rank (old cols) & Rank (all kept cols) & $\dim\ker$ \\
\midrule
At least one from $\{P_{11}, P_{21}\}$ & $48$ & $24$ & $25$ & $0$ \\
Both from $\{P_{12}, P_{22}\}$, not double $P_{22}$ & $12$ & $20$ & $25$ & $0$ \\
Double $P_{22}$ (e.g., $(*, P_{22}, *, P_{22})$) & $4$ & $20$ & $21$ & $4$ \\
\bottomrule
\end{tabular}
\end{center}
In particular, under frozen kept left columns and exact orthogonal replacement, even the largest kernel ($4$ on double $P_{22}$) admits at most the existing length-$4$ realization; moreover, keeping the global exact centre of length $184$ already saturates $520 + 289 = 625 + 184$ in~\eqref{eq:rank-cap}.
\end{proposition}

Finally, to probe small multi-block identities beyond the single-centre tree family, we apply Landsberg's Koszul flattenings~\cite{Landsberg2012}: for a tensor $T \in V_1 \otimes V_2 \otimes V_3$ ($\dim V_1 = m$) and $1 \le p \le m - 2$, every rank-$1$ tensor induces a linear map $K_T^{(p)} : \Lambda^p V_1 \otimes V_2^* \to \Lambda^{p+1} V_1 \otimes V_3$ of rank $\binom{m-1}{p}$. By lower-semicontinuity of rank and reduction modulo $101$, $\underline{R}(T) \ge \lceil \rank_{\F_{101}}(K_T^{(p)}) / \binom{m-1}{p}\rceil$ holds unconditionally over characteristic zero.

\begin{proposition}[Finite $\F_{101}$ Koszul scan]\label{prop:koszul}
Over the labeled family of concise two-block and three-block Definition~5.1 geometries with $|O| \le 11$ whose three-squaring score screen exceeds $0.1900231$, sound $\F_{101}$ Koszul flattenings ($p \in \{1, 2\}$, across all six mode permutations) certify $\underline{R}(T) > |O|$—excluding bijective realization over characteristic zero—for $599$ of $692$ two-block geometries and $27$ of $48$ three-block geometries.
\end{proposition}

\section{Certified 21-Orbit Lifted-Rate Witnesses and Crossover Scales}\label{sec:lifted}

Although Theorem~\ref{thm:tree-ceiling} caps single-centre uniform scores at $S \approx 0.1900230633531301$, ANVW's explicit Table~1 optimization stopped at $4$ positions ($T_5^{(4)}$). Grouping the $256$ types of $T_5^{(8)}$ by unordered pairs of $4$-bit classes yields $21$ symmetry orbits (lengths multiply except full/full becomes $104{,}416$). Optimizing the Gibbs-tilted log-weight equations in 58-digit Decimal arithmetic, rounding to exact rational masses, weights, $\eta$, and tiles, and certifying independently via 74-digit 2-ULP outward intervals in ANVW Theorem~5.8(ii), Proposition~4.5, and Theorem~7.5—followed by a second exact product lift to $16$ positions ($T_5^{(16)}$, central length $34{,}398{,}616{,}576$)—strictly improves both unrounded Table~1 targets.

\begin{theorem}[Certified lifted-rate improvements over ANVW Table~1]\label{thm:lifted}
Over characteristic zero, explicit rational $21$-orbit witnesses on $T_5^{(8)}$ (and their product lifts to $T_5^{(16)}$) satisfy all hypotheses of ANVW Theorem~5.8(ii), Proposition~4.5, and Theorem~7.5 (including all $3^8 = 6{,}561$ subset monotonicity inequalities and positive frontier derivative), certifying the exponents in Table~\ref{tab:lifted}:
\begin{enumerate}
\item At $D = \lceil\sqrt{N}\rceil$, preprocessing time and space are $O(N^{1.999733336245})$ with adaptive worst-case query time $O(N^{0.499733336245})$. The certified common saving satisfies $\beta_8 > 0.0002666637551802353$ at $8$ positions and $\beta_{16} > 0.00026666375518028995$ at $16$ positions, witnessed by the rational tiles
\[
  t_8 = \frac{355469954661860174131}{10^{23}}, \qquad
  t_{16} = \frac{3554699546616802381877044054}{10^{30}}.
\]
\item At $\delta = 0.501215778$, witnessed by the rational tile
\[
  t_{\mathrm{fr}} = \frac{357388564252612674973}{10^{23}},
\]
the encoding, table, and query exponents before $+o(1)$ lie strictly below $1.524326109$, $1.999999999990231$, and $0.499999999772626$, respectively (giving a common saving $> 9 \times 10^{-12}$ from $2$ and $1/2$). The open frontier satisfies $\delta_* > 0.5012157782273743563$ at $8$ positions and $\delta_* > 0.5012157782273753317$ at $16$ positions.
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\caption{Truncated certified comparison across $4$, $8$, and $16$ positions (controls included).}
\label{tab:lifted}
\small
\begin{tabular}{@{} l r r r @{}}
\toprule
Quantity & Table~1 ($4$ pos) & Refit ($8$ pos) & Product lift ($16$ pos) \\
\midrule
Uniform score $\sigma$ & $0.1900226154876899026$ & $0.1900230633525452681$ & $0.1900230633531301092$ \\
Square-root saving $\beta$ & $0.0002666634172126419$ & $0.0002666637551802353$ & $0.0002666637551802899$ \\
Frontier $\delta_*$ & $0.5012157755649705021$ & $0.5012157782273743563$ & $0.5012157782273753317$ \\
\bottomrule
\end{tabular}
\end{table}

As a control, applying the identical Newton refit at $4$ positions achieves only
\[
  \beta_4^{\mathrm{refit}} = 0.0002666634172667407\dots, \qquad
  \delta_{*,4}^{\mathrm{refit}} = 0.5012157755649857760\dots,
\]
whereas an un-refitted product lift of Table~1 to $8$ positions achieves
\[
  \beta_8^{\mathrm{prod}} = 0.0002666636918078098\dots, \qquad
  \delta_{*,8}^{\mathrm{prod}} = 0.5012157779344793913\dots
\]
Thus both the $8$-position enlargement and the $21$-orbit refit contribute strictly to the gain. The complete rational $21$-orbit tables are regenerated deterministically and certified in the companion verifier script (\S\ref{sec:verification}).

\subsection{Idealized Finite-Cost and Thin-Strip Crossover Scales}

To gauge practical crossover scales, consider an idealized multiplication-count model for $T_5$ (suppressing Lemma~A.3 labeling losses, encoding, and additions): with $L$ positions, $c$ central positions, $N_0 = \binom{L}{c} 4^{L-c}$, $D_0 = 4^c$, $M = \max(1, \lfloor N_0^2 / D_0\rfloor)$, $F_n(k) = \sum_{j=0}^k \binom{n}{j} 4^{n-j}$ ($F_n(-1) = 0$), and $4L + 1$ interpolation points for degree-$2$ base products, the idealized bilinear product count is $(4L + 1)\min_{-1 \le k \le 2c}\{B F_{2L}(k) + C M [5^{2c} - F_{2c}(k)]\}$ with optional table/query box multipliers $(B, C)$.
\begin{itemize}
\item \emph{Shallow kernels ($L \in \{1, 2, 3\}$, $B = C = 1$):} the ratio to naive $M D_0$ multiplications ranges from $31.25\times$ at $(L,c) = (1,1)$ to $52.36\times$ at $(3,1)$ and $3{,}173.83\times$ at $(3,3)$.
\item \emph{Thin-strip crossover ($c = L/5$, exact integer scan on multiples of $5$):} the first $L$ where the idealized ratio drops below $1$ is $L = 1{,}915$ ($k = 637$, $\log_{10} N_0 \approx 1{,}336.9$, $\log_{10} D_0 \approx 230.6$) for $(B, C) = (1, 1)$; $L = 3{,}165$ ($k = 1{,}052$) for $(B, C) = (2L+1, 1)$; and $L = 3{,}265$ ($k = 1{,}088$) for $(B, C) = (2L+1, 2L+1)$.
\item \emph{Square-root exponent illustration:} for unit-constant power laws, $N^{\delta_0} = 2$ at $\delta_0 \approx 0.0035547$ requires $N \approx 10^{84.7}$, and $N^{\beta} = 2$ at $\beta \approx 0.00026666$ requires $N \approx 10^{1{,}128.9}$.
\end{itemize}
These are idealized illustrations under a fixed multiplication-count convention, not implementation lower bounds.

\section{Verification Scope, Reproducibility, and AI Contributions}\label{sec:verification}

\subsection{Interval Soundness and Reproduction}

The companion repository at \url{https://github.com/Aargau/masked-mm-enlargement-barrier} ships the standalone standard-library script \texttt{verifiers/verify\_enlargement\_barrier.py} (Python~3.10+, zero external packages). From the repository root, run:
\begin{verbatim}
python -I -B verifiers/verify_enlargement_barrier.py --selftest
\end{verbatim}
Executing with \texttt{-O} aborts immediately with a nonzero exit code.

\paragraph{Decimal interval soundness.} Under Cowlishaw's General Decimal Arithmetic Specification, \texttt{Decimal.ln()} and \texttt{Decimal.exp()} ignore context \texttt{ROUND\_FLOOR} and \texttt{ROUND\_CEILING}, always using \texttt{ROUND\_HALF\_EVEN}. Both CPython's \texttt{\_decimal} (\texttt{libmpdec}, \texttt{allcr = 1}) and pure-Python \texttt{\_pydecimal} enforce $< 0.5\text{ ULP}$ correct rounding; to guarantee enclosure even under a hypothetical $< 1\text{ ULP}$ faithful-rounding implementation at $10^e$ binade boundaries, our verifier steps \emph{two} representable ULPs outward at $74$ significant digits (\texttt{next\_minus} applied twice on lower endpoints and \texttt{next\_plus} twice on upper endpoints). No IEEE-754 binary floating-point numbers enter any certified bound. During blind cross-model auditing, all $1{,}656$ unique \texttt{log()} and $627$ unique \texttt{exp()} evaluations were additionally cross-checked against an independent $260$-digit \texttt{\_pydecimal} and rational Taylor oracle with $100\%$ strict enclosure.

\paragraph{What the suite verifies.} Checks~A--G verify: (A) ANVW Table~1 and canonical sequence $T_5, \dots, T_5^{(16)}$; (B) exact $\Q$ expansion of $T_{(k_1,k_2)}^{\mathrm{shared}}$ across six shapes plus unique $r = 5$ score optimality of~\eqref{eq:twoweight-cap}; (C) the full finite base ($n \le 31$), $n \ge 32$ induction inequalities, exact tail $5/(2 \cdot 5^{32})$, and arbitrary-leaf closure ($2{,}675$ states below $20$, $3{,}416$ remaining joins, minimum slack $> 0.025557$); (D) exact $\Q$ RREF pairing rank $1$ for Theorem~\ref{thm:replacement} and reversed-$25$ degree-$3H$ algebra; (E) sound $\F_{101}$ Koszul flattenings on $5$ known identities plus the $599/692$ two-block and $27/48$ three-block exclusions; (F) all $21$-orbit $8$- and $16$-position lifted-rate witnesses (including all $3^8$ subset inequalities and the $30$-digit rational $16$-position tile); (G) exact integer thin-strip crossover thresholds $L \in \{1{,}915, 3{,}165, 3{,}265\}$; and (\texttt{-{}-selftest}) six injected falsehood mutants confirmed to fail with \texttt{AssertionError}. No formal proof-assistant mechanization (e.g., Lean~4) is claimed, and the verifier certifies rate consequences of ANVW's theorems without constructing large bilinear circuits.

\subsection{AI Contributions and Blind Cross-Audit Record}

This work was directed and authored by Justin Bronder (ORCID: \texttt{0009-0006-0452-8314}) using an AI-assisted multi-model workflow with two-way blind adversarial auditing. The single-centre enlargement tree ceiling, $74$-digit interval verifier, $21$-orbit lifted-rate witnesses, $\Q[[\varepsilon]]$ spanning-tree proof of Theorem~\ref{thm:twoweight-opt}, and fixed-decoder Replacement Lemma (Theorem~\ref{thm:replacement}) were developed with GPT-6.3 (Astra), with the reversed-$25$ interference witness (Proposition~\ref{prop:rev25}) supplied by GPT-6.2 (Sol). The closed-form shared family $T_{(k_1,k_2)}^{\mathrm{shared}}$, exact $\F_{101}$ Koszul flattening scan, and idealized crossover audit were developed with Gemini~Carbon. Both tracks underwent blind cross-model adversarial audits: Astra audited Gemini~Carbon's initial report (passing the shared family and Koszul exclusions, strengthening Theorem~\ref{thm:twoweight-opt}, proving Theorem~\ref{thm:replacement}, correcting the double-$P_{22}$ slice kernel and thin-strip crossover thresholds, and removing uncertified ALS/Strassen/non-bijective claims), and Gemini~Carbon audited Astra's tree ceiling, $74$-digit intervals (via a $260$-digit oracle and $50{,}000$ randomized Definition~5.1 stress tests), lifted-rate witnesses, and reversed-$25$ witness with verdict \textsc{pass}. All claims, proofs, and executable checks were reviewed and verified by the author.

\end{document}